\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.92in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Absolutely continuous spectrum for weakly disordered Anderson models with finite-range hopping},pdfauthor={Yan Ru Pei},pdfkeywords={Anderson model, absolutely continuous spectrum, weak disorder, finite-range hopping, Morse lemma, body-centred cubic lattice, face-centred cubic lattice}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\PP}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cM}{\mathcal M}
\newcommand{\sA}{\mathsf A}
\newcommand{\amin}{a_{\min}}
\newcommand{\Tnorm}{\|\Theta\|'}
\newcommand{\RT}{R_\Theta}
\newcommand{\GT}{G_\Theta}
\newcommand{\tilda}{\tilde a}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\diag}{diag}
\renewcommand{\Im}{\operatorname{Im}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\Src}[1]{\cite[#1]{OpenAI26}}
\title{Absolutely continuous spectrum for weakly disordered Anderson models with finite-range hopping}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 9, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(\Theta\) be a finitely supported, real and symmetric hopping on \(\Z^d\), \(d\ge3\), whose symbol \(a(k)=\sum_e\Theta(e)\cos(k\cdot e)\) attains its minimum \(\amin\) at exactly one point of the torus, with positive definite Hessian there. We prove that there is \(s_\Theta>0\) such that, for all \(0<\alpha_1<\alpha_2<s_\Theta\) and every sufficiently small fixed disorder strength \(\lambda>0\), the operator \(\Theta+\lambda V\) with independent potentials uniform on \([-1,1]\) almost surely has purely absolutely continuous spectrum on \(\amin+(\alpha_1,\alpha_2)\), and this interval lies in the spectrum. This covers finite-range hopping with non-positive off-diagonal values whose support generates \(\Z^d\), nearest-neighbour hopping of either sign on the body-centred cubic lattice, hopping \(-1\) on the face-centred cubic lattice, and nearest- plus next-nearest-neighbour hopping on \(\Z^d\) for every ratio \(t'>-1/(2(d-1))\), which is exactly the range of the hypothesis in that family. The proof transfers Theorem~1.1 of the preprint ``Absolutely Continuous Spectrum for Weak-Disorder Anderson Models in Dimensions at Least Three'' (OpenAI, September 23, 2026) from the nearest-neighbour Laplacian to such hopping, and uses its multiscale construction through its stated results. Three parts are new. The initialization near the band bottom uses a Morse chart for the density of states, bounds products of two resolvents through curved slabs, and proves the gap of the initial Ward Laplacian from support points of convex sublevel sets. A collapsed metric on the hopping graph, with edge cost \(|e|_1\), keeps every statement of the multiscale part unchanged except one constant. A monomial argument proves that off-diagonal resolvent entries do not vanish identically; it replaces a count of shortest paths, whose signed analogue can vanish for hopping of both signs.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(d\ge3\). A \emph{hopping} is a finitely supported function \(\Theta:\Z^d\to\R\) with \(\Theta(-e)=\Theta(e)\) for all \(e\). It acts on \(\ell^2(\Z^d)\) by \((\Theta\psi)(x)=\sum_{e\in\Z^d}\Theta(e)\psi(x+e)\). On \(\Omega=[-1,1]^{\Z^d}\) with the product \(\PP\) of normalized Lebesgue measures, let \(V_x(\omega)=\omega_x\), and for \(\lambda>0\) put
\begin{equation}\label{eq:model}
H_{\lambda,\omega}=\Theta+\lambda V_\omega,\qquad (V_\omega\psi)(x)=V_x(\omega)\psi(x).
\end{equation}
The \emph{symbol} of \(\Theta\) is \(a(k)=\sum_e\Theta(e)\cos(k\cdot e)\) on \(\T^d=\R^d/2\pi\Z^d\). It is real-analytic and even, \(\Theta e^{ik\cdot x}=a(k)e^{ik\cdot x}\), and the spectrum of \(\Theta\) is the range of \(a\); put \(\amin=\min a\). We write
\[
\RT=\max\{|e|_1:e\ne0,\ \Theta(e)\ne0\},\qquad \Tnorm=\sum_{e\ne0}|\Theta(e)|,
\]
and \(\GT\) for the \emph{hopping graph} on \(\Z^d\), whose edges are the pairs \(\{x,x+e\}\) with \(e\ne0\) and \(\Theta(e)\ne0\).

\medskip\noindent\textbf{Hypothesis (M).} The symbol \(a\) attains \(\amin\) at exactly one point \(k_0\in\T^d\), and \(\nabla^2a(k_0)\) is positive definite.

\medskip
Under (M) the hopping is not a multiple of the identity, so \(\RT\ge1\). For the nearest-neighbour Laplacian \(\Theta=-\sum_{j}(\delta_{e_j}+\delta_{-e_j})\), the preprint \cite{OpenAI26} proves that for each fixed small \(\lambda>0\) the spectrum of \(H_{\lambda,\omega}\) is almost surely purely absolutely continuous, with nonzero weight, on a fixed interval above the band bottom \(-2d\) \Src{Theorem~1.1}. As stated there \Src{Section~1.2}, this settles the purely absolutely continuous energy-range question of Simon's Problem~1 \cite{Sim00} for that model. We extend the result to hopping of finite range whose symbol has a unique nondegenerate minimum.

\begin{theorem}\label{thm:main}
Let \(d\ge3\) and let \(\Theta\) be a hopping that satisfies \textup{(M)}. There is \(s_\Theta>0\) with the following property. For all \(0<\alpha_1<\alpha_2<s_\Theta\) there is \(\lambda_\Theta=\lambda_\Theta(\alpha_1,\alpha_2)>0\) such that, for every fixed \(0<\lambda<\lambda_\Theta\), with \(I=\amin+(\alpha_1,\alpha_2)\), almost surely
\[
I\subset\sigma(H_{\lambda,\omega}),\qquad \chi_I(H_{\lambda,\omega})\ell^2(\Z^d)\subset\cH_{\mathrm{ac}}(H_{\lambda,\omega}).
\]
In particular the spectral restriction of \(H_{\lambda,\omega}\) to \(I\) is purely absolutely continuous and \(\chi_I(H_{\lambda,\omega})\ne0\).
\end{theorem}

Here \(\chi_I(H)\) is the spectral projection and \(\cH_{\mathrm{ac}}(H)\) the absolutely continuous subspace of \(H\). The number \(s_\Theta\) depends only on \(\Theta\) (and \(d\)), and \(\lambda_\Theta\) on \(\Theta,\alpha_1,\alpha_2\); the proof gives no explicit value of \(\lambda_\Theta\). The interval does not depend on \(\lambda\), and the probability-one event may. For the nearest-neighbour Laplacian, Theorem~\ref{thm:main} gives the conclusion of \Src{Theorem~1.1} on the windows \(-2d+(\alpha_1,\alpha_2)\), \(0<\alpha_1<\alpha_2<s_\Theta\), in place of the windows \(I_d\) there.

\begin{corollary}[Hopping of one sign]\label{cor:ferro}
Suppose that \(\supp\Theta\setminus\{0\}\) generates \(\Z^d\) as a group.
\begin{enumerate}
\item[\textup{(i)}] If \(\Theta(e)\le0\) for all \(e\ne0\), then \textup{(M)} holds with \(k_0=0\).
\item[\textup{(ii)}] If \(\Theta(e)\ge0\) for all \(e\ne0\) and \(\GT\) is bipartite, then there is \(\kappa\in\{0,\pi\}^d\) with \(\cos(\kappa\cdot e)=-1\) for every \(e\in\supp\Theta\setminus\{0\}\), and \textup{(M)} holds with \(k_0=\kappa\).
\end{enumerate}
In both cases the conclusion of Theorem~\textup{\ref{thm:main}} holds.
\end{corollary}

For a lattice \(\Gamma\subset\Z^3\) and a hopping on \(\Gamma\), we say that the conclusion of Theorem~\ref{thm:main} holds if it holds for the corresponding operator \(\Theta+\lambda V\) on \(\ell^2(\Gamma)\), with \(V_x\), \(x\in\Gamma\), independent and uniform on \([-1,1]\), and with \(\amin\) the bottom of the spectrum of \(\Theta\). Writing \(\Gamma\) in a basis turns such an operator into one of the form \eqref{eq:model} on \(\Z^3\).

\begin{corollary}[Three families]\label{cor:lattices}
The conclusion of Theorem~\textup{\ref{thm:main}} holds in the following cases.
\begin{enumerate}
\item[\textup{(a)}] The body-centred cubic lattice \(\Gamma_B=\{x\in\Z^3:x_1\equiv x_2\equiv x_3\pmod 2\}\), with hopping \(\sigma\) between nearest neighbours, that is \(\Theta(v)=\sigma\) for the eight vectors \(v\in\{-1,1\}^3\), for either sign \(\sigma\in\{-1,1\}\). Here \(\amin=-8\).
\item[\textup{(b)}] The face-centred cubic lattice \(\Gamma_F=\{x\in\Z^3:x_1+x_2+x_3\in2\Z\}\), with hopping \(-1\) between nearest neighbours, that is \(\Theta(v)=-1\) for the twelve vectors \(v\) with two entries in \(\{-1,1\}\) and one entry \(0\). Here \(\amin=-12\).
\item[\textup{(c)}] \(\Z^d\), \(d\ge3\), with \(\Theta(\pm e_j)=-1\) and \(\Theta(\pm e_i\pm e_j)=-t'\) for \(i\ne j\), all other values zero, for every real \(t'>-1/(2(d-1))\). Here \(\amin=-2d-2t'd(d-1)\).
\end{enumerate}
\end{corollary}

\begin{remark}[Sharpness in (c)]\label{rem:sharp}
For \(t'\le-1/(2(d-1))\) hypothesis (M) fails for the hopping of Corollary~\ref{cor:lattices}(c). So (c) covers exactly the parameters of that family for which (M) holds. The proof is in Section~\ref{sec:proofs}.
\end{remark}

\begin{remark}[Face-centred cubic lattice with hopping \(+1\)]\label{rem:fcc}
In Cartesian coordinates \(q\in\R^3\) the symbol of hopping \(+1\) between nearest neighbours of \(\Gamma_F\) is \(a(q)=4(\cos q_1\cos q_2+\cos q_1\cos q_3+\cos q_2\cos q_3)\). The bracket is affine in each \(\cos q_j\in[-1,1]\), so its minimum over the cube is attained at a vertex and equals \(-1\). Thus \(\amin=-4\), attained at \(q=(\pi,u,0)\) for every \(u\in\R\), and the image of this line in the dual torus is infinite. Hypothesis (M) fails and Theorem~\ref{thm:main} does not apply; we do not know whether its conclusion holds for this model.
\end{remark}

\paragraph{What is new and what is reused.} The proof follows \cite{OpenAI26}: a finite-volume resolvent certificate \Src{Proposition~2.1}, proved by the multiscale construction of \Src{Sections~3--8}, and its conversion into spectral information \Src{Proposition~9.2}. We use \Src{Sections~2 and~4--8} through their stated results. Theorem~\ref{thm:main} therefore rests on these sections as written, and in particular on the proof of \Src{Proposition~2.1}, which gives an existential threshold in every dimension \(d\ge3\); for \(d\ge4\) we do not use the explicit threshold of \Src{Definition~8.2 and Proposition~8.3}. The following proofs are new. (1) The initialization (Section~\ref{sec:init}): \Src{Lemma~3.5 and Proposition~3.6} use the coordinates \(x_j=2\sin(k_j/2)\), in which the nearest-neighbour symbol is \(|x|^2\), and the fact that the difference of two shifted cosine sums is linear. We replace them by a Morse chart for the density of states (Lemma~\ref{lem:dos}), an integration by parts on the torus for all \(C^2\)-close symbols, a bound for products of two resolvents through curved slabs (Lemma~\ref{lem:absprod}), and a gap bound from support points of convex sublevel sets (Lemma~\ref{lem:gap}). (2) The interface with \Src{Sections~2 and~4--8} (Section~\ref{sec:interface}): the collapsed metric is defined on the hopping graph with edge cost \(|e|_1\), terminal components are connected in the hopping graph, and four proofs are edited (Lemma~\ref{lem:interface}); all statements stay as printed except \Src{Lemma~7.1}, where a constant \(2M\) becomes \(2\RT M\). (3) The spectral readout (Section~\ref{sec:readout}): for signed hopping the number of shortest paths in \Src{proof of Proposition~9.2} is replaced by a signed sum, which can vanish, and we use instead a monomial that only one walk produces (Lemma~\ref{lem:nonvanish}).

\paragraph{Organization.} Section~\ref{sec:setting} sets up notation, reduces to \(k_0=0\) and lists what is used from \cite{OpenAI26}. Section~\ref{sec:init} proves the initialization, Section~\ref{sec:interface} the interface lemma and the certificate, and Section~\ref{sec:readout} the spectral readout. Section~\ref{sec:proofs} proves Theorem~\ref{thm:main}, the corollaries and Remark~\ref{rem:sharp}, and Section~\ref{sec:remarks} collects remarks.

\section{Setting, reductions, and what is used from \texorpdfstring{\cite{OpenAI26}}{the source}}\label{sec:setting}

\paragraph{Notation.} \(|\cdot|\) is the Euclidean norm and \(|\cdot|_1\), \(|\cdot|_\infty\) are the \(\ell^1\) and \(\ell^\infty\) norms. For \(L\ge1\), \(\T_L=(\Z/L\Z)^d\), \(N=L^d\), and \(\cK_L=(2\pi/L)\Z^d\bmod 2\pi\subset\T^d\) is the dual grid. As in \cite{OpenAI26}, \(\dist\) is the nearest-neighbour graph distance on \(\Z^d\) or \(\T_L\). For \(\zeta\in\T^d\), \(|\zeta|\) is the norm of its representative in \([-\pi,\pi)^d\). For \(r<\pi\) we identify the ball \(B(0,r)\subset\R^d\) with its image in \(\T^d\), and we regard \(a\) also as a \(2\pi\Z^d\)-periodic function on \(\R^d\). Lebesgue measure on \(\R^d\) or \(\T^d\) is \(|\cdot|\); torus integrals are written with \(dk/(2\pi)^d\). For a function \(f\) of class \(C^j\), \(\|f\|_{C^j}=\max_{i\le j}\sup\|\nabla^if\|\), with operator norms of multilinear forms. Citations of the form \cite[Proposition~2.1]{OpenAI26} or \cite[(20)]{OpenAI26} refer to the statements and equations of \cite{OpenAI26} as numbered in its PDF.

\begin{lemma}[Reductions]\label{lem:reductions}
Let \(\Theta\) satisfy \textup{(M)}.
\begin{enumerate}
\item[\textup{(i)}] \(k_0\in\{0,\pi\}^d\). Multiplication \(U\) by \(e^{ik_0\cdot x}\in\{-1,1\}\) is a real orthogonal involution commuting with \(V_\omega\), and \(U\Theta U\) is the hopping \(\Theta'(e)=\cos(k_0\cdot e)\Theta(e)\), with the same support and symbol \(a(\cdot+k_0)\). The same \(U\) acts on \(\T_L\) for even \(L\).
\item[\textup{(ii)}] \(\supp\Theta\setminus\{0\}\) generates \(\Z^d\), so \(\GT\) is connected; so is its image on \(\T_L\) for \(L>2\RT\).
\item[\textup{(iii)}] For \(L>2\RT\), distinct \(e\in\supp\Theta\) are distinct modulo \(L\), and \((\Theta_Lf)(x)=\sum_e\Theta(e)f(x+e)\) defines a real symmetric, translation-invariant matrix on \(\T_L\) whose eigenvalues are \(a(k)\), \(k\in\cK_L\), with eigenvectors \(x\mapsto e^{ik\cdot x}\). If \(\Theta(0)=0\), then \(\|\Theta_L\|\le\Tnorm\) and \(\|\Theta\|\le\Tnorm\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since \(a\) is even, \(-k_0\) is also a minimum point, so \(2k_0\in2\pi\Z^d\). As \(e^{2ik_0\cdot x}=1\), \((U\Theta U\psi)(x)=\sum_e\Theta(e)e^{ik_0\cdot e}\psi(x+e)\), and \(e^{ik_0\cdot e}=\cos(k_0\cdot e)\). Since \(\sin(k_0\cdot e)=0\), \(\cos((k+k_0)\cdot e)=\cos(k_0\cdot e)\cos(k\cdot e)\), which gives the symbol. For even \(L\), \(e^{ik_0\cdot x}\) is \(L\)-periodic.

(ii) Let \(\Gamma\) be the subgroup generated by \(S=\supp\Theta\setminus\{0\}\). If \(\Gamma\ne\Z^d\), the nontrivial finitely generated abelian group \(\Z^d/\Gamma\) has a nontrivial character. Composed with the quotient map it is a character \(x\mapsto e^{ik'\cdot x}\) of \(\Z^d\) with \(k'\ne0\) in \(\T^d\) and \(k'\cdot e\in2\pi\Z\) for \(e\in\Gamma\). Then \(a(k+k')=a(k)\) for all \(k\), so \(k_0+k'\ne k_0\) is a second minimum point, which contradicts (M). Since \(S=-S\), the vertices reachable from \(0\) in \(\GT\) form \(\Gamma=\Z^d\); by translation invariance \(\GT\) is connected, and so is its image under the quotient map to \(\T_L\).

(iii) If \(e\ne e'\) lie in \(\supp\Theta\), then \(0<|e-e'|_\infty\le2\RT<L\). So each entry of \(\Theta_L\) is a single value \(\Theta(e)\), and symmetry of \(\Theta\) gives symmetry of \(\Theta_L\). The eigenvector statement is the identity \(\Theta e^{ik\cdot x}=a(k)e^{ik\cdot x}\) for \(k\in\cK_L\). The norm bounds follow from the Schur test, since every row and column has absolute sum \(\Tnorm\) when \(\Theta(0)=0\).
\end{proof}

By (i), and after subtracting \(\Theta(0)\), which shifts \(a\), \(\amin\) and the spectrum by the same amount, it suffices to prove Theorem~\ref{thm:main} for hopping with
\begin{equation}\label{eq:normal}
k_0=0,\qquad \Theta(0)=0.
\end{equation}
We assume \eqref{eq:normal} in Sections~\ref{sec:init}--\ref{sec:readout}. Then \(a(0)=\amin\) and \(\nabla a(0)=0\).

\paragraph{What is used from \cite{OpenAI26}.} The proof of \Src{Theorem~1.1} combines \Src{Proposition~2.1}, a certificate for the damped resolvent of the periodic model on \(\T_L\), \(L=4^{20m}\), with \Src{Proposition~9.2}, which converts it into the spectral statement. We follow the same route. The statements of \cite{OpenAI26} enter as follows.
\begin{itemize}
\item \emph{Used as stated}, with the model, the collapsed metric and the energy window replaced as in Lemma~\ref{lem:interface}: \Src{Lemma~2.2}; \Src{Lemmas~3.1--3.4}, which concern the nearest-neighbour comparator \(\Lambda\) and lattice geometry, not the hopping; \Src{Lemmas~4.1--4.7 and Proposition~4.8}; \Src{Lemmas~5.2--5.7 and Proposition~5.8}; \Src{Lemmas~6.1, 6.4, 6.5, Corollary~6.3 and Proposition~6.6}; \Src{Propositions~7.3--7.5}; \Src{Proposition~8.1}; \Src{Lemma~9.1}.
\item \emph{Same statement, proof changed here}: \Src{Lemmas~5.1, 6.2 and~7.2} (Lemma~\ref{lem:interface}); \Src{Proposition~3.6} (Proposition~\ref{prop:init}).
\item \emph{Statement changed}: \Src{Lemma~3.5} is replaced by Lemma~\ref{lem:dos}; in \Src{Lemma~7.1} the constant \(2M\) becomes \(2\RT M\); \Src{Propositions~2.1 and~9.2} are used for the new model and window (Propositions~\ref{prop:certificate} and~\ref{prop:readout}).
\item \emph{Not used}: \Src{Definition~8.2 and Proposition~8.3}, the explicit threshold for \(d\ge4\) in \Src{Theorem~1.1}, and \Src{Corollary~1.2}.
\end{itemize}

\section{The initialization near a nondegenerate minimum}\label{sec:init}

This section replaces \Src{Lemma~3.5} and the parts of the proof of \Src{Proposition~3.6} that use the nearest-neighbour dispersion. We assume \eqref{eq:normal}.

\paragraph{Constants and a convex blend.} Let \(\sA=\nabla^2a(0)\), let \(\mu_0>0\) be its smallest eigenvalue, \(\mu_1=\|\sA\|\), and \(A_j=\|a\|_{C^j(\T^d)}\). Fix \(\psi_0\in C^\infty(\R)\) with \(0\le\psi_0\le1\), \(\psi_0=1\) on \((-\infty,1]\) and \(\psi_0=0\) on \([2,\infty)\). For \(0<r_0\le\frac12\) put \(\psi(k)=\psi_0(|k|/r_0)\), so that \(\|\nabla^j\psi\|\le C_\psi r_0^{-j}\) for \(j\le3\), and let \(q(k)=\amin+\frac12k\cdot\sA k\) and
\[
\tilda=q+\psi\,(a-q)\qquad\text{on }\R^d,
\]
with \(a\) taken on \(B(0,1)\subset(-\pi,\pi)^d\). Since \(a-q\) and its first two derivatives vanish at \(0\), Taylor's formula gives \(\|\nabla^j(a-q)(k)\|\le A_3|k|^{3-j}\) for \(|k|\le1\) and \(j=0,1,2\). The Leibniz rule then gives a constant \(C_1\), depending only on \(d\) and \(\psi_0\), with
\begin{equation}\label{eq:blend}
\|\nabla^2\tilda-\sA\|\le C_1A_3r_0,\qquad \|\nabla^3\tilda\|\le C_1A_3,\qquad \tilda=a\text{ on }B(0,r_0),\qquad \tilda=q\text{ off }B(0,2r_0);
\end{equation}
the bound on \(\nabla^3\tilda\) does not depend on \(r_0\), because \(\|\nabla^j\psi\|\,\|\nabla^{3-j}(a-q)\|\le C_\psi r_0^{-j}A_3(2r_0)^j\) on \(B(0,2r_0)\). Choose \(r_0\le\frac12\) with \(C_1A_3r_0\le\mu_0/2\). Then
\begin{equation}\label{eq:convex}
\tfrac{\mu_0}{2}\le\nabla^2\tilda\le\Lambda_2\quad\text{on }\R^d,\qquad \Lambda_2:=\mu_1+\tfrac{\mu_0}{2},\qquad \|\nabla^3\tilda\|\le\Lambda_3:=C_1A_3.
\end{equation}
Put \(G_1=2\Lambda_2/\mu_0\) and \(G_2=2\Lambda_3(1+G_1)^2/\mu_0\). These do not depend on \(r_0\), so we may decrease \(r_0\), keeping \eqref{eq:convex}, until \(3\Lambda_2G_2r_0\le\mu_0/4\). Put \(r_1=r_0/2\). Since \(\tilda=a\) on \(B(0,r_0)\) and \(\nabla a(0)=0\),
\begin{equation}\label{eq:nearzero}
|\nabla a(k)|\ge\tfrac{\mu_0}{2}|k|,\qquad a(k)-\amin\le\tfrac{\Lambda_2}{2}|k|^2\qquad(|k|<r_0).
\end{equation}

\paragraph{The Morse chart.} We use the Morse lemma in the following form.

\begin{lemma}[{Milnor \cite[Lemma~2.2, p.~6]{Mil63}}]\label{lem:morse}
Let \(p\) be a nondegenerate critical point of index \(0\) of a smooth function \(f\) on an \(n\)-dimensional manifold. Then there are smooth local coordinates \(y=(y^1,\dots,y^n)\) on a neighbourhood of \(p\), with \(y(p)=0\), in which \(f=f(p)+|y|^2\).
\end{lemma}

Milnor states the lemma for every index \(\lambda\), with \(f=f(p)-\sum_{i\le\lambda}(y^i)^2+\sum_{i>\lambda}(y^i)^2\); the index of \(a\) at \(0\) is \(0\) because \(\sA\) is positive definite. Taking the inverse of the chart on a small ball, we obtain \(\rho_0>0\) and a \(C^\infty\) diffeomorphism \(\Phi\) from \(B(0,\rho_0)\subset\R^d\) onto an open neighbourhood \(U\) of \(0\) in \(\T^d\) with
\begin{equation}\label{eq:chart}
a(\Phi(x))=\amin+|x|^2,\qquad J(x):=|\det D\Phi(x)|\ \text{ smooth and positive on }B(0,\rho_0).
\end{equation}

\paragraph{The constant \(s_\Theta\) and the window.} By (M) and compactness, \(\inf\{a(k)-\amin:k\notin W\}>0\) for every open \(W\ni0\). Fix \(s_\Theta>0\) with \(2s_\Theta<\rho_0^2\) and
\begin{equation}\label{eq:sublevel}
\{k\in\T^d:\ a(k)-\amin<2s_\Theta\}\subset B(0,r_1)\cap U.
\end{equation}
All choices so far depend only on \(\Theta\). Given \(0<\alpha_1<\alpha_2<s_\Theta\), put
\begin{equation}\label{eq:window}
I=\amin+(\alpha_1,\alpha_2),\qquad \cJ=[j_-,j_+],\quad j_-=\tfrac{\alpha_1}{2},\quad j_+=\tfrac{\alpha_2+s_\Theta}{2}.
\end{equation}
Then \(\overline I\subset\amin+\operatorname{int}\cJ\) and \(\cJ\subset(0,s_\Theta)\); the set \(\amin+\cJ\) plays the role of \(-2d+\cJ_d\) in \Src{Section~3.2}. From now on, constants \(c,C\) depend only on \(d\), \(\Theta\), \(\alpha_1\) and \(\alpha_2\). Let
\[
K'=\{k\in\T^d:\ a(k)-\amin\in[j_-/16,\,2s_\Theta)\},\qquad g_0=\tfrac{\mu_0}{2}\Bigl(\tfrac{j_-}{8\Lambda_2}\Bigr)^{1/2}.
\]
By \eqref{eq:sublevel}, \(K'\subset B(0,r_1)\); by \eqref{eq:nearzero}, \(|k|^2\ge2(a(k)-\amin)/\Lambda_2\ge j_-/(8\Lambda_2)\) on \(K'\), hence
\begin{equation}\label{eq:gradlower}
|\nabla a|\ge g_0\quad\text{on }K'.
\end{equation}

\subsection{Density of states and resolvent integrals}

\begin{lemma}[Replaces {\Src{Lemma~3.5}}]\label{lem:dos}
\begin{enumerate}
\item[\textup{(i)}] For \(0<s<2s_\Theta\), \(|\{k\in\T^d:a(k)-\amin\le s\}|=\int_{B(0,\sqrt s)}J(x)\,dx\), and the normalized density of \(a-\amin\) is
\[
\rho(s)=\frac{s^{d/2-1}}{2(2\pi)^d}\int_{S^{d-1}}J(\sqrt s\,\omega)\,d\sigma(\omega),\qquad 0<s<2s_\Theta,
\]
which is \(C^\infty\) and positive. The function \(G_0(z)=\int(a(k)-z)^{-1}dk/(2\pi)^d\), \(\Im z>0\), extends continuously from above to \(\amin+\cJ\), and \(\Im G_0(\alpha+i0)=\pi\rho(\alpha-\amin)\in[c,C]\) there.
\item[\textup{(ii)}] There is \(\varepsilon_1>0\) such that for every real \(b\in C^2(\T^d)\) with \(\|b-a\|_{C^2}\le\varepsilon_1\), uniformly in \(\alpha\in\amin+\cJ\) and \(0<v\le1\),
\[
\int\frac{dk/(2\pi)^d}{|b(k)-\alpha-iv|}\le C\log(2/v),\qquad \Bigl|\int\frac{dk/(2\pi)^d}{(b(k)-\alpha-iv)^2}\Bigr|\le C\log(2/v).
\]
In particular \Src{(13)} holds for \(a\) on \(\amin+\cJ\).
\end{enumerate}
\end{lemma}

\begin{proof}
(i) By \eqref{eq:sublevel} and \eqref{eq:chart}, for \(s<2s_\Theta<\rho_0^2\) the set \(\{a-\amin\le s\}\) lies in \(U\) and equals \(\Phi(\overline{B(0,\sqrt s)})\). Its volume is \(\int_{B(0,\sqrt s)}J=\int_0^{\sqrt s}r^{d-1}\int_{S^{d-1}}J(r\omega)\,d\sigma\,dr\); differentiation in \(s\) gives the formula, which is \(C^\infty\) in \(s>0\), and \(J>0\) gives positivity. The continuity of \(G_0\) up to \(\amin+\cJ\) and the value of its imaginary part follow from the Stieltjes argument of \Src{proof of Lemma~3.5}, with a cutoff supported in \((0,2s_\Theta)\) and equal to \(1\) near \(\cJ\); that argument uses only that the density is smooth and positive on the support of the cutoff. The bounds \(c\le\pi\rho\le C\) on \(\cJ\) hold because \(\rho\) is continuous and positive on the compact set \(\cJ\subset(0,2s_\Theta)\).

(ii) Fix \(\psi_1\in C^\infty_c(\R)\) with \(0\le\psi_1\le1\), \(\psi_1=1\) on \([j_-/2,(j_++s_\Theta)/2]\) and \(\supp\psi_1\subset[j_-/4,3s_\Theta/2]\). Let \(\varepsilon_1=\min(j_-/16,\,s_\Theta/4,\,g_0/4)\) and \(\chi_b=\psi_1(b-\amin)\). On \(\supp\chi_b\) we have \(a-\amin\in[j_-/4-\varepsilon_1,\,3s_\Theta/2+\varepsilon_1]\), so \(\supp\chi_b\subset K'':=\{a-\amin\in[j_-/8,7s_\Theta/4]\}\subset K'\), and \(|\nabla b|\ge|\nabla a|-\varepsilon_1\ge3g_0/4\) there by \eqref{eq:gradlower}.

\emph{Far part.} Where \(\chi_b<1\), \(b-\amin\notin[j_-/2,(j_++s_\Theta)/2]\), so \(|b-\alpha|\ge\delta_\cJ:=\min(j_-/2,(s_\Theta-j_+)/2)>0\) for \(\alpha-\amin\in\cJ\). The integrals over \(\{\chi_b<1\}\) and of \((1-\chi_b)(b-\alpha-iv)^{-2}\) are therefore at most \(\delta_\cJ^{-1}\) and \(\delta_\cJ^{-2}\).

\emph{Integration by parts.} The vector field \(W=\chi_b\nabla b/|\nabla b|^2\) is \(C^1\) and periodic, and \(W\cdot\nabla(b-\alpha-iv)^{-1}=-\chi_b(b-\alpha-iv)^{-2}\). The divergence theorem on \(\T^d\) gives
\[
\int\chi_b\,(b-\alpha-iv)^{-2}\,dk=\int(\operatorname{div}W)\,(b-\alpha-iv)^{-1}\,dk,
\]
with \(|\operatorname{div}W|\le\|\psi_1'\|_\infty+(d+2)(A_2+\varepsilon_1)(3g_0/4)^{-2}\) and \(\supp\operatorname{div}W\subset\supp\chi_b\). Both bounds thus reduce to a bound on \(\int_{\supp\chi_b}|b-\alpha-iv|^{-1}\).

\emph{Shell measure.} By uniform continuity of \(\nabla a\) there is \(\rho_K>0\) with \(|\nabla a(k')-\nabla a(k)|\le g_0/4\) whenever \(|k'-k|\le\rho_K\). Cover the compact set \(K''\) by finitely many balls \(B_m=B(k_m,\rho_K)\) with \(k_m\in K''\); their number depends only on \(a\) and the window. With \(e_m=\nabla a(k_m)/|\nabla a(k_m)|\) we get \(\nabla a\cdot e_m\ge3g_0/4\) and \(\nabla b\cdot e_m\ge g_0/2\) on \(B_m\). On each chord of \(B_m\) parallel to \(e_m\), \(b\) increases with slope at least \(g_0/2\), so \(\{|b-\alpha'|\le s\}\) meets the chord in length at most \(4s/g_0\). By Fubini,
\[
|\{k\in\supp\chi_b:\ |b(k)-\alpha'|\le s\}|\le C_Ks\qquad(\alpha'\in\R,\ s>0),
\]
with \(C_K\) independent of \(b\).

\emph{Dyadic sum.} Since \(|b-\alpha|\le C\), split \(\supp\chi_b\) into \(\{|b-\alpha|\le v\}\) and the shells \(\{2^{j-1}v<|b-\alpha|\le2^jv\}\), \(1\le j\le\log_2(C/v)+1\). Each piece contributes at most \(2C_K\), which gives \(\int_{\supp\chi_b}|b-\alpha-iv|^{-1}\le C\log(2/v)\).
\end{proof}

\subsection{Products of two resolvents}

\begin{lemma}[Replaces the absolute-product bound {\Src{(20)}}]\label{lem:absprod}
Fix \(0<a_0\le B\). There are \(C,t_0>0\) such that, for \(0<t\le t_0\), every \(z\) with \(\Re z\in\amin+\cJ\) and \(a_0t\le\Im z\le Bt\), \(R(k)=(a(k)-z)^{-1}\), and every \(\zeta\in\T^d\setminus\{0\}\),
\[
t\int|R(k)R(k+\zeta)|\,\frac{dk}{(2\pi)^d}\le\frac{Ct\log^2(1/t)}{|\zeta|}.
\]
\end{lemma}

\begin{proof}
Take \(t_0\le\min(1/e,1/B)\) and put \(E'=\Re z\), so \(E'-\amin\le j_+<s_\Theta\).

\emph{Region I}, where \(a(k)-\amin\ge2s_\Theta\) or \(a(k+\zeta)-\amin\ge2s_\Theta\). The corresponding denominator satisfies \(|a-z|\ge2s_\Theta-j_+\ge s_\Theta\). By Lemma~\ref{lem:dos}(ii) for \(b=a\) and translation invariance, this region contributes at most \(2t\,s_\Theta^{-1}\,C\log(2/(a_0t))\le Ct\log(1/t)\le C't\log^2(1/t)/|\zeta|\), as \(|\zeta|\le\pi\sqrt d\).

\emph{Region II}, where both excesses are below \(2s_\Theta\). By \eqref{eq:sublevel}, \(k\) and \(k+\zeta\) lie in \(B(0,r_1)\). If \(k'\in B(0,r_1)\) represents \(k+\zeta\), then \(|k'-k|<2r_1\le\frac12<\pi\), so \(k'-k\) is the representative of \(\zeta\) in \([-\pi,\pi)^d\). Hence in Region II we may compute in \(\R^d\) with \(k+\zeta\in B(0,r_1)\), and the region is empty unless \(|\zeta|<2r_1=r_0\). For \(s_1,s_2>0\) let
\[
S(\zeta;s_1,s_2)=\{k\in\R^d:\ k,k+\zeta\in B(0,r_1),\ |a(k)-E'|\le s_1,\ |a(k+\zeta)-E'|\le s_2\}.
\]
\emph{Claim:} \(|S(\zeta;s_1,s_2)|\le C_As_1s_2/|\zeta|\) for \(0<|\zeta|<r_0\).

The translation \(k\mapsto k+\zeta\) maps \(S(\zeta;s_1,s_2)\) onto \(S(-\zeta;s_2,s_1)\), so we may assume \(s_1\le s_2\). Since \(\tilda=a\) on \(B(0,r_0)\), we may replace \(a\) by \(\tilda\) in the definition of \(S\). Put \(\phi(k)=\tilda(k+\zeta)-\tilda(k)\), \(\hat\zeta=\zeta/|\zeta|\), and write \(k=y+w\hat\zeta\) with \(y\in\zeta^\perp\), \(w\in\R\). Then \(\nabla\phi(k)=\cM(k)\zeta\) with \(\cM(k)=\int_0^1\nabla^2\tilda(k+u\zeta)\,du\), so by \eqref{eq:convex}
\begin{equation}\label{eq:phi}
\partial_w\phi\ge\tfrac{\mu_0}{2}|\zeta|,\qquad |\nabla\phi|\le\Lambda_2|\zeta|,\qquad \|\nabla^2\phi\|\le\Lambda_3|\zeta|,
\end{equation}
and \(\nabla^2\phi(k)=0\) unless \(k\) or \(k+\zeta\) lies in \(B(0,2r_0)\), because \(\nabla^2\tilda=\sA\) off \(B(0,2r_0)\); as \(|\zeta|<r_0\), both cases give \(k\in B(0,3r_0)\).

\emph{Level sets.} For each \(y\), \(w\mapsto\phi(y+w\hat\zeta)\) is an increasing \(C^2\) bijection of \(\R\), so for each \(\tau\in\R\) there is a unique \(g_\tau(y)\) with \(\phi(y+g_\tau(y)\hat\zeta)=\tau\). The map \(k\mapsto(P k,\phi(k))\), with \(P\) the orthogonal projection onto \(\zeta^\perp\), is a \(C^2\) bijection of \(\R^d\) onto \(\zeta^\perp\times\R\) with Jacobian \(\partial_w\phi>0\); its inverse \(\Psi(y,\tau)=y+g_\tau(y)\hat\zeta\) is a \(C^2\) diffeomorphism with \(|\det D\Psi|=1/\partial_w\phi\le2/(\mu_0|\zeta|)\). For \(v\in\zeta^\perp\), differentiate \(\phi(\gamma(s))=\tau\) along \(\gamma(s)=y+sv+g_\tau(y+sv)\hat\zeta\), where \(\gamma'=v+(\nabla g_\tau\cdot v)\hat\zeta\) and \(\gamma''=\nabla^2g_\tau[v,v]\,\hat\zeta\). With \eqref{eq:phi} this gives
\[
|\nabla g_\tau|=\frac{|P\nabla\phi|}{\partial_w\phi}\le G_1,\qquad |\nabla^2g_\tau[v,v]|=\frac{|\nabla^2\phi[\gamma',\gamma']|}{\partial_w\phi}\le\frac{2\Lambda_3}{\mu_0}(1+G_1)^2|v|^2=G_2|v|^2,
\]
and \(\nabla^2g_\tau(y)=0\) unless \(\Psi(y,\tau)\in B(0,3r_0)\).

\emph{Uniform convexity on slices.} Let \(F_\tau(y)=\tilda(\Psi(y,\tau))\) on \(\zeta^\perp\cong\R^{d-1}\). Then
\[
\nabla^2F_\tau[v,v]=\nabla^2\tilda[\gamma',\gamma']+(\nabla\tilda(\Psi)\cdot\hat\zeta)\,\nabla^2g_\tau[v,v]\ge\tfrac{\mu_0}{2}|\gamma'|^2-|\nabla\tilda(\Psi)|\,G_2|v|^2 .
\]
Here \(|\gamma'|\ge|v|\), and where \(\nabla^2g_\tau\ne0\) we have \(|\Psi|<3r_0\), hence \(|\nabla\tilda(\Psi)|\le3\Lambda_2r_0\) since \(\nabla\tilda(0)=0\). By the choice of \(r_0\),
\begin{equation}\label{eq:sliceconvex}
\nabla^2F_\tau\ge\tfrac{\mu_0}{4}\quad\text{on all of }\zeta^\perp .
\end{equation}
So \(F_\tau\) is uniformly convex and coercive, with a unique minimizer \(y_*\).

\emph{Slice bound.} Let \(Y_\tau=\{y\in\zeta^\perp:\ \Psi(y,\tau)\in B(0,r_1),\ |F_\tau(y)-E'|\le s_1\}\). If \(y_0\in Y_\tau\), then by \eqref{eq:sliceconvex} \(|y_0-y_*|\le(4/\mu_0)|\nabla F_\tau(y_0)|\le(4/\mu_0)\Lambda_2r_1(1+G_1)=:\rho_1\), since \(\nabla F_\tau(y_0)\cdot v=\nabla\tilda(\Psi)\cdot\gamma'\). Every \(y\in Y_\tau\) satisfies \(|y|\le|\Psi(y,\tau)|<r_1\), so \(Y_\tau\subset B(y_*,\rho_{\max})\) with \(\rho_{\max}=2r_1+\rho_1\). In polar coordinates \(y=y_*+\rho\omega\), \(\omega\in S^{d-2}\subset\zeta^\perp\), put \(f_\omega(\rho)=F_\tau(y_*+\rho\omega)\). Then \(f_\omega'(0)=0\) and \(f_\omega''\ge\mu_0/4\), so \(f_\omega'(\rho)\ge\mu_0\rho/4\) and \(f_\omega\) increases; the set \(\{\rho\le\rho_{\max}:|f_\omega(\rho)-E'|\le s_1\}\) is an interval \([\rho_a,\rho_b]\), and
\[
\int_{\rho_a}^{\rho_b}\rho^{d-2}\,d\rho\le\frac4{\mu_0}\int_{\rho_a}^{\rho_b}\rho^{d-3}f_\omega'(\rho)\,d\rho\le\frac{8}{\mu_0}\rho_{\max}^{d-3}s_1,
\]
where we used \(d-3\ge0\). Integrating over \(\omega\) gives \(|Y_\tau|_{d-1}\le C_ss_1\), with \(C_s=|S^{d-2}|\,8\rho_{\max}^{d-3}/\mu_0\). This is the convex-slice argument of \Src{proof of Proposition~3.6, paragraph ``An absolute-product bound''}, here on the curved slices \(\{\phi=\tau\}\); it includes tangency, since no lower bound on \(\nabla F_\tau\) is used.

\emph{Change of variables.} On \(S=S(\zeta;s_1,s_2)\) we have \(|\phi|\le s_1+s_2\), and \(\Psi(y,\tau)\in S\) implies \(y\in Y_\tau\). Hence
\[
|S|=\iint\mathbf 1_S(\Psi(y,\tau))\,|\det D\Psi|\,dy\,d\tau\le\frac{2}{\mu_0|\zeta|}\int_{|\tau|\le s_1+s_2}|Y_\tau|\,d\tau\le\frac{2}{\mu_0|\zeta|}\,2(s_1+s_2)\,C_ss_1\le\frac{8C_s}{\mu_0}\,\frac{s_1s_2}{|\zeta|},
\]
which proves the claim with \(C_A=8C_s/\mu_0\).

\emph{Dyadic sum}, as in \Src{proof of Proposition~3.6}. In Region II split each denominator into the bins \(|a-z|<2a_0t\) and \(2^ja_0t\le|a-z|<2^{j+1}a_0t\), \(1\le j\le J_t\), with \(J_t\le C\log(1/t)\) since \(|a-z|\le C\). On the \(j\)-th bin \(|a-E'|\le\sigma_j:=2^{j+1}a_0t\) and \(|R|\le2/\sigma_j\), using \(\Im z\ge a_0t\) for \(j=0\). By the claim, a pair of bins contributes at most \(t\cdot4\sigma_j^{-1}\sigma_{j'}^{-1}\cdot C_A\sigma_j\sigma_{j'}/|\zeta|=4C_At/|\zeta|\), and there are \((J_t+1)^2\) pairs.
\end{proof}

\subsection{The gap at small grid frequencies}

\begin{lemma}[Replaces the lower bound {\Src{(25)}}]\label{lem:gap}
Fix \(0<a_0\le B\). There are \(\zeta_0,c,c',t_0>0\) such that the following holds for \(0<t\le t_0\), every \(L\) with \(2\pi\sqrt d/L\le c't\), every \(z\) with \(\Re z\in\amin+\cJ\) and \(a_0t\le\Im z\le Bt\), and every \(\zeta\in\cK_L\) with \(0<|\zeta|\le\zeta_0\): with \(R(k)=(a(k)-z)^{-1}\),
\[
\frac t2\,\frac1N\sum_{k\in\cK_L}|R(k)-R(k+\zeta)|^2\ge c\,\frac{|\zeta|^2}{(t+|\zeta|)^2}.
\]
\end{lemma}

\begin{proof}
Put \(\alpha=\Re z\), \(e=\zeta/|\zeta|\), \(\Lambda_1=\|\nabla a\|_\infty\) and \(\Lambda_2'=\|\nabla^2a\|_\infty\). On \(K'\) let \(n=\nabla a/|\nabla a|\); then \(\|\nabla n\|\le\Lambda_2'/g_0\) by \eqref{eq:gradlower}.

\emph{Support point.} The set \(K_\alpha=\{k\in\overline{B(0,r_0)}:a(k)\le\alpha\}\) is convex, since \(a=\tilda\) is convex on \(\overline{B(0,r_0)}\) by \eqref{eq:convex}; it is compact and nonempty, and \(K_\alpha\subset B(0,r_1)\) by \eqref{eq:sublevel}. Let \(k_e\) maximize \(e\cdot k\) over \(K_\alpha\). Since \(K_\alpha\) lies in the open ball \(B(0,r_0)\), \(a(k_e)=\alpha\); as \(k_e\in K'\), \(\nabla a(k_e)\ne0\), and the Lagrange condition gives \(n(k_e)=e\). For \(y\perp e\) with \(|y|\le r_1\), the point \(k_e+y\) lies in \(\overline{B(0,r_0)}\), and the convexity bound \eqref{eq:convex} gives
\begin{equation}\label{eq:support}
\alpha+\tfrac{\mu_0}{4}|y|^2\le a(k_e+y)\le\alpha+\tfrac{\Lambda_2'}{2}|y|^2 .
\end{equation}

\emph{A patch of the level set.} Fix \(\theta_1=\pi/4<\theta_0=\pi/3\) and
\[
\rho_n=\min\Bigl(\frac{(1-\cos\theta_1)g_0}{\Lambda_2'},\ \frac{j_-}{2\Lambda_1},\ \frac{s_\Theta}{\Lambda_1}\Bigr).
\]
For \(|k-k_e|\le\rho_n/2\) we have \(|a(k)-\alpha|\le\min(j_-/4,s_\Theta/2)\), so \(a(k)-\amin\in[3j_-/4,\,j_++s_\Theta/2]\) and the ball \(\overline{B(k_e,\rho_n/2)}\), being connected, lies in \(K'\subset B(0,r_1)\). On it \(|n-e|\le(1-\cos\theta_1)/2\), hence \(n\cdot e=1-|n-e|^2/2\ge\cos\theta_1\). For \(t\) small define the subsets of \(K'\)
\[
P_e=\{k:\ |a(k)-\alpha|\le t,\ n(k)\cdot e\ge\cos\theta_0\},\qquad P_e^-=\{k:\ |a(k)-\alpha|\le t/2,\ n(k)\cdot e\ge\cos\theta_1\}.
\]

\emph{Volume of \(P_e^-\).} Fix \(\rho_y\le\min(\rho_n/4,r_1)\) with \(\Lambda_2'\rho_y^2/2\le g_0\cos\theta_1\,\rho_n/8\). For \(y\perp e\), \(|y|\le\rho_y\), consider \(h(w)=a(k_e+y+we)\) on \(|w|\le\rho_n/4\). These points lie in \(\overline{B(k_e,\rho_n/2)}\), where \(\nabla a\cdot e=|\nabla a|\,n\cdot e\ge g_0\cos\theta_1\); so \(h'\in[g_0\cos\theta_1,\Lambda_1]\). By \eqref{eq:support}, \(h(0)\in(\alpha,\alpha+g_0\cos\theta_1\rho_n/8]\) for \(y\ne0\), and \(h(0)=\alpha\) for \(y=0\). Hence \(h\) crosses \(\alpha\) at some \(w(y)\in[-\rho_n/8,0]\), and \(|h-\alpha|\le t/2\) on an interval of length \(t/\Lambda_1\) around \(w(y)\), which lies in \([-\rho_n/4,\rho_n/4]\) for small \(t\). These points belong to \(P_e^-\), so by Fubini \(|P_e^-|\ge(t/\Lambda_1)|B^{d-1}(\rho_y)|=:c_Pt\).

\emph{Grid points.} Let \(\delta=t/(2\Lambda_1)\). If \(k\in P_e^-\) and \(|k'-k|\le\delta\), then \(|a(k')-\alpha|\le t\), and the segment from \(k\) to \(k'\) lies in \(K'\) for small \(t\), so \(n(k')\cdot e\ge\cos\theta_1-\Lambda_2'\delta/g_0\ge\cos\theta_0\) for small \(t\). Thus the \(\delta\)-neighbourhood of \(P_e^-\) lies in \(P_e\). The mesh cells of \(\cK_L\) have diameter \(2\pi\sqrt d/L\le\delta\) once \(c'\le1/(2\Lambda_1)\). Assigning to each point of \(P_e^-\) the corner grid point of its cell, as in \Src{proof of Proposition~3.6, (24)}, gives \(N^{-1}\#(\cK_L\cap P_e)\ge(2\pi)^{-d}c_Pt\).

\emph{Lower bound.} On \(P_e\), \(\nabla a\cdot e\ge c_1:=g_0\cos\theta_0\). Let \(\zeta_0=c_1/(2\Lambda_2')\). For \(|\zeta|\le\zeta_0\) and \(u\in[0,1]\), \(\nabla a(k+u\zeta)\cdot e\ge c_1/2\), so \(a(k+\zeta)-a(k)\ge c_1|\zeta|/2\). Moreover \(|a(k)-z|\le(1+B)t\) and \(|a(k+\zeta)-z|\le(1+B)t+\Lambda_1|\zeta|\). Since \(|R(k)-R(k+\zeta)|=|a(k+\zeta)-a(k)|\,|R(k)|\,|R(k+\zeta)|\), the grid points of \(P_e\) alone contribute at least \(\frac t2\,(2\pi)^{-d}c_Pt\cdot c|\zeta|^2/(t^2(t+|\zeta|)^2)\).
\end{proof}

\subsection{The initial state}

\begin{proposition}[{\Src{Proposition~3.6}} for \(\Theta\)]\label{prop:init}
Assume \eqref{eq:normal} and fix \(0<\alpha_1<\alpha_2<s_\Theta\). There are \(\lambda_0>0\) and positive constants \(a_0,B,c,C,C_0\), all depending only on \(d,\Theta,\alpha_1,\alpha_2\), such that the statement of \Src{Proposition~3.6} holds with \(I_d\) replaced by \(I\), the free hopping matrix \(H_0\) by \(\Theta_L\), and the dispersion by the symbol \(a\) of \(\Theta\). That is, for \(0<\lambda<\lambda_0\), the scales \Src{(3)}, \(m\ge4n_0\), \(L=4^{20m}\), every \(E\in I\) and \(t=t_{n_0}\), there is a unique \(r\) in \(\cB=\{|\Re r|\le B,\ a_0\le\Im r\le B\}\) with
\[
r=\frac1N\sum_{k\in\cK_L}\frac1{a(k)-E-tr},
\]
depending continuously on \(E\). For \(g=(\Theta_L-E-tr)^{-1}\) and \(h,K,F,D,X\) as in \Src{Section~2.3}, one has \(g_{ii}=r\), \(\|K\|\le1/10\), \(\max_i\sum_j|h_{ij}|^4\le t^{1+\delta}/10\), \(\ker D=\C\mathbf 1\), and the comparisons \Src{(15)} hold on neutral charges, with the nearest-neighbour Laplacian \(\Lambda\) of \Src{Section~2.4}.
\end{proposition}

\begin{proof}
We follow \Src{proof of Proposition~3.6} paragraph by paragraph; \(L>2\RT\) by Lemma~\ref{lem:reductions}(iii).
\begin{enumerate}
\item \emph{The scalar fixed point.} The boundary values \(G_0(\alpha+i0)\), \(\alpha\in\amin+\cJ\), form a compact subset of the upper half-plane by Lemma~\ref{lem:dos}(i), and \(\overline I\subset\amin+\operatorname{int}\cJ\) by \eqref{eq:window}. The contraction estimate uses the second bound of Lemma~\ref{lem:dos}(ii) for \(b=a\). The grid errors \Src{(16)--(17)} use only \(\|\nabla a\|_\infty\). The rest of the paragraph, including \Src{(18)}, is unchanged.
\item \emph{The Fourier symbols} \Src{(19)} and the Parseval identities hold for every translation-invariant \(\Theta_L\) with real even symbol.
\item \emph{The absolute-product bound} \Src{(20)} is Lemma~\ref{lem:absprod}, valid for all \(\zeta\ne0\); its grid error is as in \cite{OpenAI26}.
\item \emph{Smallness of \(K\).} Let \(\zeta_1=\varepsilon_1/A_3\). For \(|\zeta|\le\zeta_1\) use the identity \(1/(XY)=\int_0^1du/[(1-u)X+uY]^2\) of \cite{OpenAI26} with \(X=a(k)-z\), \(Y=a(k+\zeta)-z\); the interpolated denominator is \(a_u(k)-z\) with the real symbol \(a_u=(1-u)a+ua(\cdot+\zeta)\), and \(\|a_u-a\|_{C^2}\le A_3|\zeta|\le\varepsilon_1\). Lemma~\ref{lem:dos}(ii) gives \(|\widehat K(\zeta)|\le Ct\log(1/t)+\varepsilon_L\). This replaces the cosine sum with shifted phases of \cite{OpenAI26}, and covers a larger range than \(|\zeta|\le\sqrt t\). For \(|\zeta|>\zeta_1\), Lemma~\ref{lem:absprod} gives \(|\widehat K(\zeta)|\le Ct\log^2(1/t)/\zeta_1+\varepsilon_L\).
\item \emph{The fourth-power rows} \Src{(21)} follow from Lemma~\ref{lem:absprod} as in \cite{OpenAI26}; the frequency sum \(N^{-1}\sum_{\zeta\ne0}|\zeta|^{-2}\) is bounded because \(d\ge3\).
\item \emph{The gap.} The upper bound \Src{(23)} uses only that \(a\) is Lipschitz. For \(0<|\zeta|\le\zeta_0\), Lemma~\ref{lem:gap} and the identity \Src{(22)} give \Src{(25)}; the hypothesis \(2\pi\sqrt d/L\le c't\) holds for small \(t\), since \(L\ge4^{80n_0}\) and \(t\asymp4^{-n_0}\). For \(|\zeta|\ge\zeta_0\), Lemma~\ref{lem:absprod} gives \(|\widehat F(\zeta)|\le Ct\log^2(1/t)/\zeta_0+\varepsilon_L<1/2\). Hence \Src{(26)} holds.
\item \emph{The three inverse-form bounds} follow verbatim: they use \Src{(26)}, the bound \(|\widehat F(\zeta)|\le C\sqrt t\log^2(1/t)+\varepsilon_L\) for \(|\zeta|\ge\sqrt t\) from Lemma~\ref{lem:absprod}, and the symbol \Src{(9)} of the nearest-neighbour comparator.
\item \emph{The choice of \(\lambda_0\)} is as in \cite{OpenAI26}: all smallness conditions hold once \(t_{n_0}\) is small. \qedhere
\end{enumerate}
\end{proof}

\section{The interface with the multiscale construction}\label{sec:interface}

We assume \eqref{eq:normal}, so \(\GT\) is connected (Lemma~\ref{lem:reductions}(ii)), and \(L>2\RT\).

\begin{definition}[Collapsed metric on the hopping graph]\label{def:metric}
Let \(G_{\Theta,L}\) be the image of \(\GT\) in \(\T_L\), with edges \(\{i,i+e\}\), \(e\in\supp\Theta\setminus\{0\}\). For a set \(T\subset\T_L\) of terminal sites, a \emph{terminal component} is a connected component of the subgraph of \(G_{\Theta,L}\) induced on \(T\). Give the edge \(\{i,i+e\}\) the cost \(0\) if \(i\in T\) or \(i+e\in T\), and the cost \(|e|_1\) otherwise. The collapsed metric \(d_T\) is the resulting shortest-path pseudometric; ports at the same physical site have distance \(0\).
\end{definition}

\begin{lemma}\label{lem:metric}
Let \(\cH=\Theta_L+D\) with \(D\) real diagonal, let \(\T_L=A\sqcup T\) with \((\cH-E)_{TT}\) invertible, and let \(M=(\cH-E)_{AA}-(\cH-E)_{AT}(\cH-E)_{TT}^{-1}(\cH-E)_{TA}\).
\begin{enumerate}
\item[\textup{(a)}] \((\cH-E)_{TT}\) is block diagonal over the terminal components. For \(i\ne j\) in \(A\), \(M_{ij}\ne(\Theta_L)_{ij}\) only if \(i\) and \(j\) are both adjacent in \(G_{\Theta,L}\) to one terminal component.
\item[\textup{(b)}] \(d_\emptyset(u,v)\ge\dist(u,v)\) for all \(u,v\).
\item[\textup{(c)}] If \(i,j\) are adjacent to one terminal component, then \(d_T(i,j)=0\). For \(i\ne j\) in \(A\) with \(M_{ij}\ne0\), either \(d_T(i,j)=0\), or \(M_{ij}=\Theta(e)\) with \(j=i+e\), \(e\in\supp\Theta\setminus\{0\}\), and \(d_T(i,j)\le|e|_1\le\RT\).
\item[\textup{(d)}] Every edge cost is at most \(\RT\), and \(|d_T(z,i)-d_T(z,j)|\le d_T(i,j)\) for all \(z,i,j\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Sites of \(T\) in different terminal components are not adjacent, so the corresponding entries of \(\Theta_L\), and of \(\cH-E\), vanish. Hence \((\cH-E)_{TT}\) and its inverse are block diagonal, and \(M_{ij}-(\cH-E)_{ij}=-\sum_C(\cH-E)_{iC}[(\cH-E)_{CC}]^{-1}(\cH-E)_{Cj}\), where \((\cH-E)_{iC}\ne0\) only if \(i\) is adjacent to \(C\). (b) An edge \(\{u,u+e\}\) has cost \(|e|_1\ge\dist(u,u+e)\) when \(T=\emptyset\); sum along a path. (c) If \(i\sim c\) and \(j\sim c'\) with \(c,c'\) in one component \(C\), a path from \(i\) through \(C\) to \(j\) uses only edges that touch \(T\). The second assertion follows from (a), since an off-diagonal entry of \(\Theta_L\) is nonzero only on an edge \(\{i,i+e\}\), whose cost is at most \(|e|_1\). (d) is clear.
\end{proof}

\begin{lemma}[Interface lemma]\label{lem:interface}
Assume \eqref{eq:normal} and fix the window \eqref{eq:window}. In \Src{Sections~2 and~4--8} make the following replacements.
\begin{enumerate}
\item[\textup{(R1)}] \emph{Model.} The matrix \(H_m\) of \Src{Section~2.1} is \(\Theta_L+\lambda\diag V\), \(L=4^{20m}\).
\item[\textup{(R2)}] \emph{Terminal components.} A connected component of terminal sites is a terminal component in the sense of Definition~\textup{\ref{def:metric}}, and the description of the off-diagonal entries of \(M\) in \Src{Section~2.3} is replaced by Lemma~\textup{\ref{lem:metric}(a)}.
\item[\textup{(R3)}] \emph{Collapsed metric.} \(d_T\) is the pseudometric of Definition~\textup{\ref{def:metric}}, in \Src{Sections~2.4 and~5.1}, at the beginning of \Src{Section~6}, and in \Src{Section~7.1}.
\item[\textup{(R4)}] \emph{Lemma~7.1.} In \Src{Lemma~7.1}, \(2M\) is replaced by \(2\RT M\) in the hypothesis \(\cL>2M\) and in the conclusion.
\item[\textup{(R5)}] \emph{Window and constants.} \(I_d\) is replaced by \(I\) and \(-2d+\cJ_d\) by \(\amin+\cJ\); constants allowed to depend on \(d\) and \(I_d\) may depend on \(d,\Theta,\alpha_1,\alpha_2\). \Src{Lemma~3.5 and Proposition~3.6} are replaced by Lemma~\textup{\ref{lem:dos}} and Proposition~\textup{\ref{prop:init}}; \Src{Lemmas~3.1--3.4} are unchanged.
\end{enumerate}
Then every lemma, corollary and proposition of \Src{Sections~2 and~4--8}, other than \Src{Definition~8.2 and Proposition~8.3}, holds with these replacements. Apart from \textup{(R4)} the statements are otherwise unchanged; in particular the constant \(\frac12\) and the exponent \(1.03\) in \Src{(67), (114), (128)} and in the bound \(d_T\ge\frac12\dist-t^{-1.03}\) of \Src{Section~2.4} stay as printed. The proofs of \cite{OpenAI26} apply verbatim, except those of \Src{Lemmas~5.1, 6.2, 7.1 and~7.2}, which are modified as in \textup{(a)--(d)} below. The constants in \Src{Lemmas~5.1 and~6.2}, and the lower bound on \(n_0\) in \Src{Lemma~7.2}, depend also on \(\RT\) and \(\Tnorm\).
\end{lemma}

\begin{proof}
\emph{Where the hopping enters.} A reading of \Src{Sections~2 and~4--8} for every use of the hopping, of nearest-neighbour adjacency and of the number \(2d\) of neighbours finds exactly the following.
\begin{itemize}
\item \Src{Section~2.1} and \Src{the completion of the proof of Proposition~2.1 in Section~8.3}: the model \(H_m\); this is (R1).
\item \Src{Section~2.3}: almost sure invertibility of true principal matrices, which holds for every hopping, because in a principal determinant the monomial \(\prod_{i\in S}V_i\) arises only from the diagonal; the Ward identity \Src{(5)} and the Ward Laplacian, which need only that \(M\) be real symmetric; and the structure of the Schur complement, which is (R2).
\item \Src{Sections~2.4 and~5.1}, the beginning of \Src{Section~6}, and \Src{Section~7.1}: the definition of \(d_T\), which is (R3). Only lower bounds on \(d_T\) in terms of \(\dist\) are used in \cite{OpenAI26}. The input \Src{(67)} is ``initially immediate'': for \(T=\emptyset\) it holds by Lemma~\ref{lem:metric}(b). That every nonlocal entry of \(M\) joins points at \(d_T\)-distance zero is Lemma~\ref{lem:metric}(c).
\item \Src{Section~4}: no use of the hopping. The arguments concern a real symmetric matrix and its ports, the comparator \(\Lambda\), and \Src{Lemma~3.2}.
\item \Src{Section~5}: the proof of \Src{Lemma~5.1} counts at most \(2d\) direct entries per row, each of modulus one; see (a). \Src{Lemma~5.2} tilts by \(e^{u\dist}\) with the nearest-neighbour distance, and \Src{Lemmas~5.3--5.7 and Proposition~5.8} use tiles, the comparator, nearest-neighbour distance tails and lattice counts, entering through \Src{(67)--(69)}; they are unchanged.
\item \Src{Section~6}: the proof of \Src{Lemma~6.2} uses direct lattice hops, the support \(\{d_T(i,B)\le1\}\) of the source, and at most \(2d\) direct neighbours of modulus one; see (b). \Src{Lemmas~6.1, 6.4, 6.5} use unitarity, the Ward identity, rank-one updates and invertibility; \Src{Corollary~6.3} follows from \Src{Lemma~6.2}; \Src{Proposition~6.6} uses \Src{(114)}, monitoring cubes and \Src{Lemma~5.1}. They are unchanged.
\item \Src{Section~7}: the snapshot components join pending sites at nearest-neighbour distance at most \(R_j=4^{8j}\), and the edits of a clearing lie within nearest-neighbour distance \(D_s\) of its anchor. Distinct groups are separated by \(R_j-2\ell_j>\RT\), so terminal sites of different groups are never adjacent in \(G_{\Theta,L}\), as in the nearest-neighbour case. \Src{Lemma~7.1} uses unit edge costs; see (c). The proof of \Src{Lemma~7.2} starts from the ordinary metric and sums the losses of \Src{Lemma~7.1}; see (d). \Src{Propositions~7.3--7.5} use cube energies, translations along nearest-neighbour paths and Poincar\'e inequalities on cubes, all for the comparator; their decay hypothesis \Src{(131)} follows from \Src{Corollary~6.3} and \Src{(128)} as in \cite{OpenAI26}, and the window enters \Src{Proposition~7.5} through \Src{Proposition~3.6}, which is (R5). They are unchanged.
\item \Src{Section~8}: \Src{Proposition~8.1} counts nearest-neighbour balls, tiles and components at scale \(R_j\), and is unchanged. \Src{Section~8.4} specifies the explicit threshold through the nearest-neighbour matrix and is not used.
\end{itemize}
In all other places the hopping does not appear. It remains to give the modified proofs. Fix \(a>0\) as below; the elementary bound \(e^x-1\le2x\) for \(0\le x\le1\) is used with \(x=at\RT\le1\), which holds when \(a\le1/\RT\) and \(t\le1\).

\emph{(a) \Src{Lemma~5.1}.} Let the damping satisfy \(-\Im M\ge c_pt\), so \(\|M^{-1}\|\le(c_pt)^{-1}\), and let \(Q=\diag(e^{at\,d_T(z,\cdot)})\). Conjugation multiplies \(M_{ij}\) by \(e^{\pm at(d_T(z,i)-d_T(z,j))}\). By Lemma~\ref{lem:metric}(c),(d), entries with \(d_T(i,j)=0\) are unchanged; these include the diagonal, every Schur-correction entry and every entry that mixes a direct hop with a Schur correction. Every other nonzero entry is a direct hop \(\Theta(e)\) with \(d_T(i,j)\le\RT\), and changes by at most \(|\Theta(e)|(e^{at\RT}-1)\le2at\RT|\Theta(e)|\). By the Schur test, \(\|Q^{\pm1}MQ^{\mp1}-M\|\le2at\RT\Tnorm\). For \(a\le\min\{1/\RT,\,c_p/(4\RT\Tnorm)\}\) a Neumann series gives \(\|Q^{-1}M^{-1}Q\|\le2/(c_pt)\), and the \((z,j)\) entry of \(Q^{-1}gQ\) is \(g_{zj}e^{at\,d_T(z,j)}\). Multiplying by \(\sqrt t\) gives \Src{(68)}. The port representation and \Src{(69)} follow as in \cite{OpenAI26}.

\emph{(b) \Src{Lemma~6.2}.} In the notation of its proof, the source \(f=-\cM_{RB}g_{BB}z\) is supported on \(\{i:d_T(i,B)\le\RT\}\) by Lemma~\ref{lem:metric}(c). Put \(\rho_i=(d_T(i,B)-\RT)_+\), which is \(1\)-Lipschitz in \(d_T\), so \(\mathcal Ef=f\) for \(\mathcal E=\diag(e^{at\rho_i})\). The diagonal and all entries at \(d_T\)-distance zero commute with \(\mathcal E\); a direct hop changes by at most \(|\Theta(e)|(e^{at\RT}-1)\), so \(\|E_a\|\le2at\RT\Tnorm\). With \(a\le\min\{1/\RT,\,c_p/(4\RT\Tnorm)\}\), the rest of the proof gives \(\Pi_{ii}\le Ce^{-2at\rho_i}\). Since \((x-\RT)_+\ge(x-1)_+-(\RT-1)\) and \(t\le1\),
\[
\Pi_{ii}\le Ce^{2a\RT}\exp\{-2at(d_T(i,B)-1)_+\},\qquad i\in R,
\]
which is \Src{(85)} with a larger constant. \Src{Corollary~6.3} follows as in \cite{OpenAI26}.

\emph{(c) \Src{Lemma~7.1}.} The statement becomes: if \(d_T(u,v)\ge c\dist(u,v)-\mu\), the new groups \(O_a\) have at most \(M\) sites each, \(\dist(O_a,O_{a'})\ge R-2\ell\) for \(a\ne a'\), and \(\cL=c(R-2\ell)-\mu>2\RT M\), then
\[
d_T'(u,v)\ge c\Bigl(1-\frac{2\RT M}{\cL}\Bigr)\dist(u,v)-\mu-2\RT M .
\]
In the proof, a simple minimizing path meets \(k\ge1\) groups. Each new terminal site lies on at most two edges of the path, each of old cost at most \(\RT\) by Lemma~\ref{lem:metric}(d), so the cost drops by at most \(2\RT Mk\). The bound \(A\ge(k-1)\cL\) on the old cost \(A\) is proved as in \cite{OpenAI26}, and \(d_T'(u,v)\ge A-2\RT Mk\ge(1-2\RT M/\cL)A-2\RT M\) gives the claim.

\emph{(d) \Src{Lemma~7.2}.} The statement is unchanged. In its proof, (c) is applied with \(M=Cn_h\). The ordinary metric before any clearing satisfies \(d_\emptyset\ge\dist\) by Lemma~\ref{lem:metric}(b), so the induction starts with \(c=1\), \(\mu=0\). The multiplicative losses are at most \(C\RT\sum_{j\ge n_0}t_j^{-1-e_h}/R_j\le C\RT\sum_{j\ge n_0}4^{-j(7-e_h)}\), which is small for \(n_0\) large depending on \(\RT\). The additive defects through stage \(j\) are at most \(C\RT\sum_{i=n_0}^jt_i^{-1-e_h}\le C'\RT\,t_j^{-1-e_h}\le t_j^{-1.03}\) for small \(t_j\), since \(1+e_h=1.0046<1.03\). Finally \(\cL>2\RT M\), because \(R_j=4^{8j}\) while \(\RT M\le C\RT\,t_j^{-1-e_h}\). Hence \Src{(128)} holds with the constant \(\frac12\).
\end{proof}

\begin{proposition}[{\Src{Proposition~2.1}} for \(\Theta\)]\label{prop:certificate}
Let \(d\ge3\), let \(\Theta\) satisfy \textup{(M)} and \eqref{eq:normal}, and let \(0<\alpha_1<\alpha_2<s_\Theta\). There are \(\lambda_0=\lambda_0(d,\Theta,\alpha_1,\alpha_2)\in(0,1)\) and \(c,C>0\) such that the statement of \Src{Proposition~2.1} holds with \(H_m=\Theta_L+\lambda\diag V\) on \(\T_L\) and with \(I\) in place of \(I_d\).
\end{proposition}

\begin{proof}
The proof of \Src{Proposition~2.1} occupies \Src{Sections~3--8} and ends with \Src{the completion of the proof of Proposition~2.1 in Section~8.3}. By Lemma~\ref{lem:interface} it applies with the replacements (R1)--(R5). Outside its Section~3, \cite{OpenAI26} refers to \Src{Proposition~3.6 and Lemmas~3.1--3.3}; Proposition~\ref{prop:init} supplies the former with the same roles of the constants, and the latter are unchanged. The explicit threshold of \Src{Section~8.4} is not used: \Src{Proposition~2.1} is existential in every \(d\ge3\), and so is \(\lambda_0\).
\end{proof}

\section{The spectral readout}\label{sec:readout}

\begin{lemma}[Off-diagonal resolvent entries]\label{lem:nonvanish}
Assume \eqref{eq:normal}, let \(\lambda>0\) and \(x\ne y\) in \(\Z^d\). For \(\PP\)-almost every \(\omega\), the function \(z\mapsto G_{xy}(z)=\langle\delta_x,(H_{\lambda,\omega}-z)^{-1}\delta_y\rangle\) does not vanish identically on \(\{\Im z>0\}\).
\end{lemma}

\begin{proof}
Let \(\ell\ge1\) be the distance from \(x\) to \(y\) in \(\GT\), which is finite by Lemma~\ref{lem:reductions}(ii), and let \(x=x_0,x_1,\dots,x_\ell=y\) be a shortest path in \(\GT\), with steps \(e_i=x_i-x_{i-1}\in\supp\Theta\setminus\{0\}\). Put \(n=2\ell+1\). Since \(\Theta(0)=0\), \((H^n)_{xy}\) is a sum over sequences \(w_0=x,w_1,\dots,w_n=y\) in which each step is a \emph{hop} \(w_k-w_{k-1}\in\supp\Theta\setminus\{0\}\), of weight \(\Theta(w_k-w_{k-1})\), or a \emph{stay} \(w_k=w_{k-1}\), of weight \(\lambda V_{w_k}\). Thus \((H^n)_{xy}=P_{xy}(V)\) is a polynomial in the finitely many \(V_u\) with \(u\) within \(\GT\)-distance \(n\) of \(x\).

We claim that the coefficient of \(m_*=\prod_{i=0}^\ell V_{x_i}\) in \(P_{xy}\) is \(\lambda^{\ell+1}\prod_{i=1}^\ell\Theta(e_i)\ne0\). Each stay contributes one factor \(V\), so a sequence contributing to \(m_*\) has exactly \(\ell+1\) stays and \(n-\ell-1=\ell\) hops. Its hops form a walk of length \(\ell\) from \(x\) to \(y\) in \(\GT\), hence a geodesic, which visits \(\ell+1\) distinct sites \(u_0,\dots,u_\ell\) with \(\dist_{\GT}(x,u_k)=k\). The stays occur at visited sites, and \(m_*\) requires a stay at each of the \(\ell+1\) distinct sites \(x_i\); so \(\{u_k\}=\{x_i\}\), and \(\dist_{\GT}(x,x_i)=i\) forces \(u_i=x_i\). Since \(m_*\) is square-free, each \(x_i\) carries exactly one stay. Hence the sequence is unique: stay at \(x_0\), hop by \(e_1\), stay at \(x_1\), \dots, hop by \(e_\ell\), stay at \(x_\ell\). Its weight is \(\lambda^{\ell+1}\prod_i\Theta(e_i)\,m_*\).

So \(P_{xy}\) is a nonzero polynomial. Its zero set has Lebesgue measure zero and the law of the finitely many \(V_u\) involved is absolutely continuous, so \(\PP(P_{xy}(V)=0)=0\). Off this null set, the expansion \(G_{xy}(z)=-\sum_{k\ge0}(H^k)_{xy}z^{-k-1}\) for \(|z|>\|H\|\) has a nonzero coefficient, so \(G_{xy}\not\equiv0\) there. As \(G_{xy}\) is analytic on the connected set \(\C\setminus[-\|H\|,\|H\|]\), which contains the upper half-plane, \(G_{xy}\) does not vanish identically on it.
\end{proof}

For nearest-neighbour hopping, \Src{proof of Proposition~9.2} uses that \((H^\ell)_{xy}\) is \((-1)^\ell\) times the number of shortest lattice paths. For signed finite-range hopping the corresponding sum \(\sum\prod_i\Theta(e_i)\) over geodesics can vanish; the additional stays in Lemma~\ref{lem:nonvanish} single out one geodesic.

\begin{proposition}[{\Src{Proposition~9.2}} for \(\Theta\)]\label{prop:readout}
Assume \eqref{eq:normal}. Then \Src{Proposition~9.2} holds with \(H_m=\Theta_{L_m}+\lambda\diag V\) on \(\T_{L_m}\), \(L_m=4^{20m}\), and with \(H_{\lambda,\omega}=\Theta+\lambda V_\omega\).
\end{proposition}

\begin{proof}
The proof of \Src{Proposition~9.2} applies with three changes. It uses \Src{Lemma~9.1} as stated, and otherwise only that the operators are bounded and real symmetric, that the hopping is translation invariant, that the \(V_x\) are independent and uniform, and that the hopping column of a site lies in \(\ell^2\). The invertibility of true principal matrices holds as in Lemma~\ref{lem:interface}.

\emph{(a) Norm.} \(\|H_{\lambda,\omega}\|\le\Tnorm+\lambda\) replaces \(2d+\lambda\) at the beginning of \Src{Section~9}.

\emph{(b) Volume comparison} (\Src{paragraph ``Infinite volume and the first boundary conclusion''}). Let \(H'\) be \(\Theta\) on \(\Z^d\) or \(\Theta_L\) on \(\T_L\), possibly with some hopping entries deleted, plus a real diagonal, and let \(G'=(H'-E-i\eta)^{-1}\), \(0<\eta\le1\), so \(\|G'\|\le1/\eta\). Conjugate by \(e^{\pm a\eta\min(\dist(x,\cdot),n)}\); the weight is \(1\)-Lipschitz along nearest-neighbour steps, so an entry \(\Theta(e)\) changes by at most \(|\Theta(e)|(e^{a\eta|e|_1}-1)\le2a\eta\RT|\Theta(e)|\) for \(a\le1/\RT\). By the Schur test the perturbation has norm at most \(2a\eta\RT\Tnorm\le\eta/2\) if also \(a\le1/(4\RT\Tnorm)\). A Neumann series and \(n\to\infty\) give
\[
|G'(x,y)|\le2\eta^{-1}e^{-a\eta\dist(x,y)}.
\]
Let \(\Lambda_m=\{x:|x|_\infty\le\lfloor L_m/4\rfloor\}\), which embeds in \(\T_{L_m}\) and in \(\Z^d\), and couple the potentials on \(\Lambda_m\). In both models delete the bonds \(\mathfrak B=\{(u,v):u\in\Lambda_m,\ v\notin\Lambda_m,\ v-u\in\supp\Theta\}\); since \(|u+e|_\infty<L_m/2\), no bond wraps around the torus. The root blocks of the cut operators coincide in the two models. There are at most \(|\supp\Theta|\,\#\{u\in\Lambda_m:\dist_\infty(u,\Lambda_m^c)\le\RT\}\le C_\Theta L_m^{d-1}\) bonds, and every \(u\in\Lambda_m\) in a deleted bond has \(\dist(0,u)\ge L_m/8\) for large \(m\). The resolvent identity, with \(G^{\mathrm{cut}}_{0v}=0\) for \(v\notin\Lambda_m\), gives in each model
\[
|G_{00}-G^{\mathrm{cut}}_{00}|\le\sum_{(u,v)\in\mathfrak B}|\Theta(v-u)|\,|G^{\mathrm{cut}}_{0u}|\,|G_{v0}|\le C_\Theta L_m^{d-1}(2/\eta_m)^2e^{-a\eta_mL_m/8}.
\]
So \Src{(175)} holds with constants depending on \(\Theta\), and it is \(o(1)\) because \(\eta_mL_m\asymp4^{19m}\).

\emph{(c) Nonvanishing} (\Src{paragraph ``Boundary nonvanishing and propagation of positivity''}). The claim that \(G_{xy}(E+i0)\) exists finitely and is nonzero for almost every \(E\) is now made for \(\PP\)-almost every realization instead of every realization: by Lemma~\ref{lem:nonvanish}, \(G_{xy}\not\equiv0\) on the upper half-plane for almost every \(\omega\), and for each such \(\omega\) the Herglotz and Jensen argument of \cite{OpenAI26} applies verbatim. Intersecting over the countably many pairs and applying Fubini on the product of the energy interval and \(\Omega\) gives, as in \cite{OpenAI26}, a deterministic full-measure set \(I_0\subset I\) such that for every \(E\in I_0\), almost surely, all diagonal and off-diagonal boundary values are finite and every off-diagonal value for distinct sites is nonzero. The rest of the proof, including the rank-one propagation and the exclusion of singular mass, is unchanged.
\end{proof}

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
By Lemma~\ref{lem:reductions}(i), \(UH_{\lambda,\omega}U=\Theta(0)+\Theta''+\lambda V_\omega\), where \(\Theta''=U\Theta U-\Theta(0)\) satisfies (M) with \(k_0=0\) and \eqref{eq:normal}, and has minimum symbol value \(\amin-\Theta(0)\). Conjugation by \(U\) preserves spectra, spectral projections and absolutely continuous subspaces, and the shift by \(\Theta(0)\) moves the spectrum and the window together. So it suffices to prove the theorem for \(\Theta''\), with \(s_\Theta:=s_{\Theta''}\) from Section~\ref{sec:init}. Assume therefore \eqref{eq:normal}.

Let \(0<\alpha_1<\alpha_2<s_\Theta\) and let \(\lambda_\Theta=\lambda_0(d,\Theta,\alpha_1,\alpha_2)\) be given by Proposition~\ref{prop:certificate}. Fix \(0<\lambda<\lambda_\Theta\). For every \(E\in I\) and \(m\ge4n_0\), Proposition~\ref{prop:certificate} gives the certificate event with probability tending to one as \(m\to\infty\), hence at least \(\frac12\) for large \(m\), with constants independent of \(E\) and \(m\), and with the true potentials in \(H_m\). With \(\eta_m=s_m=u4^{-m}\), the hypotheses of Proposition~\ref{prop:readout} hold on \(I\), as in the proof of \Src{Theorem~1.1} for \(d=3\). Proposition~\ref{prop:readout} gives both assertions.
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:ferro}}]
Let \(S=\supp\Theta\setminus\{0\}\). (i) Here \(a(k)-a(0)=\sum_{e\in S}|\Theta(e)|(1-\cos(k\cdot e))\ge0\), with equality only if \(k\cdot e\in2\pi\Z\) for all \(e\in S\). Since \(S\) generates \(\Z^d\), this gives \(k\cdot e_j\in2\pi\Z\) for all \(j\), that is \(k=0\) in \(\T^d\). The Hessian \(\nabla^2a(0)=\sum_{e\in S}|\Theta(e)|\,ee^{\mathsf T}\) is positive definite, because \(S\) spans \(\R^d\).

(ii) \(\GT\) is a connected bipartite graph, invariant under translations. Let \(\chi(x)=(-1)^{n}\), where \(n\) is the length of any walk in \(\GT\) from \(0\) to \(x\); two such walks have lengths of the same parity because \(\GT\) has no odd cycles. Concatenating a walk from \(0\) to \(x\) with the translate by \(x\) of a walk from \(0\) to \(y\) shows \(\chi(x+y)=\chi(x)\chi(y)\), and \(\chi(e)=-1\) for \(e\in S\). A homomorphism \(\Z^d\to\{-1,1\}\) has the form \(\chi(x)=e^{i\kappa\cdot x}\) with \(\kappa\in\{0,\pi\}^d\), so \(\cos(\kappa\cdot e)=-1\) for \(e\in S\). As in Lemma~\ref{lem:reductions}(i), \(a(k+\kappa)=\Theta(0)+\sum_{e\in S}(-\Theta(e))\cos(k\cdot e)\), the symbol of the hopping \(-\Theta\) off the origin, which has non-positive values on \(S\). By (i), \(a(\cdot+\kappa)\) satisfies (M) at \(0\), that is, \(a\) satisfies (M) at \(\kappa\).
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:lattices}}]
(a) The vectors \(b_1=(1,1,1)\), \(b_2=(1,1,-1)\), \(b_3=(1,-1,1)\) lie in \(\Gamma_B\) and have determinant \(-4\); since \(2\Z^3\subset\Gamma_B\) and two of the eight classes mod \(2\) lie in \(\Gamma_B\), the index of \(\Gamma_B\) in \(\Z^3\) is \(4\), so they form a basis. In this basis the eight nearest-neighbour vectors are \(\pm e_1,\pm e_2,\pm e_3,\pm(e_2+e_3-e_1)\); for instance \((-1,1,1)=b_1-b_2-b_3\). These steps generate \(\Z^3\) and all have odd coordinate sum, so the hopping graph is connected and bipartite. For \(\sigma=-1\) Corollary~\ref{cor:ferro}(i) applies, and for \(\sigma=+1\) Corollary~\ref{cor:ferro}(ii) applies with \(\kappa=(\pi,\pi,\pi)\). In both cases \(\amin=-8\).

(b) The vectors \((1,1,0),(1,0,1),(0,1,1)\) lie in \(\Gamma_F\), which has index \(2\), and have determinant \(-2\), so they form a basis. In it the twelve nearest-neighbour vectors are \(\pm e_1,\pm e_2,\pm e_3,\pm(e_2-e_3),\pm(e_1-e_3),\pm(e_1-e_2)\), which generate \(\Z^3\). Corollary~\ref{cor:ferro}(i) applies, and \(\amin=a(0)=-12\).

(c) Since \(\sum_{\pm,\pm}\cos(k\cdot(\pm e_i\pm e_j))=4\cos k_i\cos k_j\),
\[
a(k)=-2\sum_j\cos k_j-4t'\sum_{i<j}\cos k_i\cos k_j,\qquad \nabla^2a(0)=(2+4t'(d-1))\,\mathrm{Id}.
\]
For \(t'\ge0\), Corollary~\ref{cor:ferro}(i) applies, since the steps \(\pm e_j\) generate \(\Z^d\). For \(-1/(2(d-1))<t'<0\), write \(c_j=\cos k_j\) and use \(1-c_ic_j\le(1-c_i)+(1-c_j)\) on \([-1,1]^2\), which is \((1-c_i)(1-c_j)\ge0\):
\[
a(k)-a(0)=2\sum_j(1-c_j)-4|t'|\sum_{i<j}(1-c_ic_j)\ge\bigl(2-4|t'|(d-1)\bigr)\sum_j(1-\cos k_j),
\]
which is positive for \(k\ne0\). So (M) holds with \(k_0=0\), and \(\amin=a(0)=-2d-2t'd(d-1)\).
\end{proof}

\begin{proof}[Proof of Remark~\textup{\ref{rem:sharp}}]
Let \(t'\le-1/(2(d-1))<0\) and suppose (M) holds. By Lemma~\ref{lem:reductions}(i), \(k_0\in\{0,\pi\}^d\). The symbol is invariant under permutations of the coordinates, so the unique minimum point is fixed by them: \(k_0=0\) or \(k_0=(\pi,\dots,\pi)\). At \(0\) the Hessian \((2+4t'(d-1))\mathrm{Id}\) is not positive definite. On the other hand, a direct evaluation gives
\[
a(\pi,\dots,\pi)-a(\pi,0,\dots,0)=\bigl(2d-2t'd(d-1)\bigr)-\bigl(-2(d-2)-2t'(d-1)(d-4)\bigr)=4(d-1)(1-2t')>0,
\]
so \((\pi,\dots,\pi)\) is not a minimum point. This contradicts (M).
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Where the hypotheses enter]\label{rem:hyp}
Real symmetry of \(\Theta\) gives the Ward identity \Src{(5)}, real Schur matrices, the rank-one step in \Src{proof of Proposition~9.2}, and the evenness of \(a\) used in Lemma~\ref{lem:reductions}(i). Finite range gives Lemma~\ref{lem:metric}, the edits (a)--(d) of Lemma~\ref{lem:interface}, the Combes--Thomas bounds \cite{CT73} in their proofs and in Proposition~\ref{prop:readout}, the polynomial in Lemma~\ref{lem:nonvanish}, and the smoothness of \(a\). Uniqueness of the minimum gives the connectivity of \(\GT\) (Lemma~\ref{lem:reductions}(ii)); together with nondegeneracy it gives Section~\ref{sec:init}. The condition \(d\ge3\) enters through \Src{Lemma~3.2}, the exponent \(d-3\ge0\) in the slice bound of Lemma~\ref{lem:absprod}, and the frequency sum in \Src{(21)}. The uniform law enters through the binary digits and \Src{Lemma~2.2}, through \Src{Lemma~9.1}, and through absolute continuity in Lemma~\ref{lem:nonvanish}.
\end{remark}

\begin{remark}[Limits of the method]\label{rem:limits}
For \(d=2\), the slice bound in Lemma~\ref{lem:absprod} fails, since the exponent \(d-3\) is negative, and \Src{Lemma~3.2} is not available. At a degenerate minimum, such as in Remark~\ref{rem:fcc}, the lower bound in \eqref{eq:convex} fails; then \(\partial_w\phi\ge c|\zeta|\) and \eqref{eq:sliceconvex} are lost in Lemma~\ref{lem:absprod}, and the patches of Lemma~\ref{lem:gap} may lie on flat pieces of the level set. A symbol with several nondegenerate minimum points and connected \(\GT\) would need a version of Lemma~\ref{lem:absprod} for pairs of distinct minima, which we have not attempted. These are limits of the method, not counterexamples.
\end{remark}

\begin{remark}[Support generating a sublattice]\label{rem:sublattice}
If \(\supp\Theta\setminus\{0\}\) generates a proper subgroup \(\Gamma\), then (M) fails, by the proof of Lemma~\ref{lem:reductions}(ii). If \(\Gamma\) has rank \(d\), then \(\ell^2(\Z^d)\) is the orthogonal sum of the finitely many spaces \(\ell^2(x+\Gamma)\), each invariant under \(H_{\lambda,\omega}\), and in a basis of \(\Gamma\) each summand carries a model of the form \eqref{eq:model} on \(\Z^d\) with the same hopping and independent uniform potentials. If that hopping satisfies (M), the conclusion of Theorem~\ref{thm:main} holds on each summand, hence for \(H_{\lambda,\omega}\). For example, hopping \(-1\) on the steps \(\pm e_i\pm e_j\) alone generates \(D_d=\{x:\sum_ix_i\in2\Z\}\), and in a basis of \(D_d\) Corollary~\ref{cor:ferro}(i) applies; for \(d=3\) each summand is the model of Corollary~\ref{cor:lattices}(b). With hopping \(+1\) instead and \(d=3\), each summand is the model of Remark~\ref{rem:fcc}, to which Theorem~\ref{thm:main} does not apply.
\end{remark}

\begin{remark}[Another route to purity]\label{rem:jl}
For the nearest-neighbour model of \cite{OpenAI26}, Jak\v{s}i\'c and Last \cite[Appendix~B]{JL26} derive the purity of the absolutely continuous spectrum directly from the boundary positivity \Src{(177)}, using \cite{JL00}. We do not use this route; with Lemma~\ref{lem:nonvanish}, the argument of \Src{Section~9} itself applies to finite-range hopping.
\end{remark}

\begin{remark}[Ancillary check]\label{rem:script}
The ancillary script \texttt{pei-2026-finite-range-ac-check.py} (Python standard library) checks with exact integer and rational arithmetic the bases and steps in Corollary~\ref{cor:lattices}(a),(b), the values \(\amin\) and the positive definiteness of the Hessians at the minimum points in (a), for both signs, and in (b), the Hessian and the identity in the proof of Remark~\ref{rem:sharp} for \(3\le d\le6\), and the minimum in Remark~\ref{rem:fcc}. It also lists the minimum points of the symbols on finite grids: one point in the examples of Corollary~\ref{cor:lattices}, and several for Remark~\ref{rem:fcc} and for \(t'=-1.1/(2(d-1))\), \(d=3,4\). The script is not used in the proofs.
\end{remark}

\end{document}